\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx,booktabs,adjustbox}
\usepackage{amsthm}
\usepackage[
  hypertexnames=false,colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={What Microscopic Information Determines Gravitational and Material Wave Energy?},
  pdfauthor={Jiaxu Wen}
]{hyperref}

\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\skewop}{skew}

\DeclareMathOperator{\essspan}{ess\,span}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\begin{document}

\title{What Microscopic Information Determines Gravitational and Material Wave Energy?}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 3 January 2027 (first edition 2 January 2027; previous version \href{https://doi.org/10.5281/zenodo.25895593}{DOI: 10.5281/zenodo.25895593})}

\begin{abstract}
When high-frequency gravitational and material waves share a null ray, their total energy streams freely while energy exchanges between sectors. What minimal incident information predicts both shares? For any specified detector family, it is the contraction of the incident real joint covariance with pulled-back observable forms on admissible state differences, yielding an exact criterion for dropping cross correlations. Over all physical continuations of four-dimensional Einstein gravity coupled to Riemannian-target scalars and Abelian gauge fields, pulling back the complex coupling differentials along scalar paths reveals a sharp dichotomy: if all nonconjugate bilinear pairings vanish, a Hermitian covariance on the active amplitudes suffices; any nonzero pairing makes the entire active real covariance observable, while uncoupled scalars add one energy. In a dilaton--axion model this jumps from nine to twenty-one observables, giving a photon-energy contrast of exactly one half on the design ray and about 0.493 across the full exit edge for identical nine-observable inputs. We prove these laws for general four-dimensional single-scale waves, exact finite-energy crossing waves, and scale-free Einstein--Maxwell or free-scalar limits ($p>3$) with local realizability, contrasting minimal charge, fixed-mass Vlasov null boundaries, angular obstructions, and ray recovery.
\end{abstract}
\maketitle

\section{Physical question, exact answer, and two sign-flip experiments}
\label{sec:intro}
Magnetic conversion between light and gravitational waves is the Gertsenshtein effect~\cite{Gert1962}; the mixing formalism also applies to other weakly coupled fields~\cite{Raffelt1988}. We ask how much information about the incident waves must survive averaging when gravity and the other fields evolve together.

When high-frequency gravitational and material waves propagate together along a null ray in a curved spacetime with resolved background fields, their summed directional energy streams collisionlessly and sources the limiting geometry, yet energy can exchange reversibly between gravity and matter. What is the smallest incident microscopic state that predicts the gravitational and material wave energies, and which correlations can be averaged away before evolution?

The exact answer has two layers. For a specified detector family along a ray, the minimal state consists of contractions of the incident real joint covariance with a basis of the pulled-back observable forms on admissible state differences, giving an exact range-projection test for dropping cross-sector correlations. Universally over all physically available future continuations of four-dimensional Einstein gravity coupled to $d$ Riemannian-target scalars and $n$ Abelian gauge fields, parallel-transporting the complex coupling differentials back along all scalar paths yields a sharp dichotomy: vanishing of every nonconjugate bilinear pairing reduces the minimal active state to a Hermitian covariance of $(1 + n + k_a)^2$ real entries, whereas a single nonzero pairing exposes the entire real symmetric covariance of $D_a(D_a + 1)/2$ entries ($D_a = 2 + 2n + r_a$), with uncoupled scalars contributing at most one total energy.

Two elementary sign-flip experiments show why sector polarization covariances and instantaneous exchange rates both miss this state. First, consider four-dimensional spacetimes of signature $(-+++)$ and zero cosmological constant obeying either Einstein--Maxwell or Einstein--massless scalar gravity,
\begin{equation}
\begin{aligned}
  \operatorname{Ric}_{ab} &= 2\!\left(F_{ac}F_b{}^c - \tfrac{1}{4}g_{ab}F_{cd}F^{cd}\right), \\
  dF &= 0, \qquad \nabla^a F_{ab} = 0, \\
  \operatorname{Ric}_{ab} &= 2\partial_a\phi\,\partial_b\phi, \qquad \Box_g\phi = 0,
\end{aligned}
\label{eq:em-scalar-systems}
\end{equation}
as alternative microscopic models. Along a resolved null ray with future covector $k$, affine tangent $L = k^\sharp$, and parallel orthonormal frame on the screen $\mathcal{S}_k = \ker k/\mathbb{R}L$, let $P = (\iota_L F)_{\mathcal{S}}$ be the resolved transverse electromagnetic field. At a point where $P = (p, 0)$ ($p > 0$), superpose a cosine wave of phase $v/\lambda$ ($k = dv$) with trace-free metric amplitude $H = \operatorname{diag}(h, -h)$ and screen potential amplitude $B = (b, 0)$ of order $\lambda$. Reversing $b \mapsto -b$ at fixed $h \neq 0$, $g$, and $F$ preserves both sector energies and both sector polarization covariances, yet after removing beam spreading $\tfrac{1}{2}\Box_g v$ the leading amplitudes obey (Supplemental Material, Sec.~1 and Appendix~A, Sec.~1)
\begin{equation}
\begin{aligned}
  h' &= -2p b, & b' &= \tfrac{1}{2}p h, \\
  (h^2/4 + b^2)' &= 0, & (b^2)' &= p b h,
\end{aligned}
\label{eq:local-rotation}
\end{equation}
where primes denote affine derivatives along $L$ and the weights $h^2/4, b^2$ include the carrier mean-square factor $1/2$. Flipping $b$ preserves total Ricci weight $h^2/4 + b^2$ and gravitational backreaction, but reverses the conversion rate $(b^2)' = p b h$ (rate difference $2p b h$). For a free massless scalar, the fast cross stress carries a longitudinal $k$ leg and the metric variation in $\Box_g\phi$ contracts a vanishing constraint bracket, so conversion vanishes identically.

\begin{figure*}[t]
  \centering
  \IfFileExists{Result.pdf}{\includegraphics[width=\linewidth]{Result.pdf}}{}
  \caption{Opposite gravitational--electromagnetic conversion under Eq.~\eqref{eq:local-rotation} for $P(\tau) = (p(\tau), 0)$ versus accumulated angle $\vartheta(\tau) = \int_0^\tau p(s)\,ds$, with identical initial sector energies $E_{\rm grav}(0) = h_0^2/4 = 3/4$, $E_{\rm em}(0) = b_0^2 = 1/4$ ($h_0 = \sqrt{3}$, $b_\pm(0) = \pm 1/2$, $E_{\rm tot} = 1$, cross moment $X_\pm(0) = \pm\sqrt{3}/4$). Left: rotation of $(h_\pm, 2b_\pm) = 2(\cos(\vartheta \pm \pi/6), \sin(\vartheta \pm \pi/6))$ on $h^2 + (2b)^2 = 4$. Right: energy shares $E_{\rm grav}^{(\pm)} = \cos^2(\vartheta \pm \pi/6)$ and $E_{\rm em}^{(\pm)} = \sin^2(\vartheta \pm \pi/6)$, reaching pure light for $(+)$ at $\vartheta = \pi/3$ and pure gravity for $(-)$ at $\vartheta = \pi/6$ (initial slopes $\pm\sqrt{3}/2$). Dotted lines show the decoupled free-scalar reference ($3/4$ and $1/4$).}
  \label{fig:opposite-conversion}
\end{figure*}

Figure~\ref{fig:opposite-conversion} illustrates Eq.~\eqref{eq:local-rotation} for $h_0 = \sqrt{3}$, $b_\pm(0) = \pm 1/2$. To embed this mechanism into exact nonlinear Einstein--Maxwell solutions, take on a small spacelike ball $\gamma = \delta$, $K = -H_0\delta$, unit lapse, zero shift, a constant nonzero electric field, and zero magnetic field of resolved normal energy $M_0$. Place eight incoming null beams along $\omega_\epsilon = (\epsilon_1, \epsilon_2, \epsilon_3)/\sqrt{3}$ ($\epsilon_i = \pm 1$) with $k = (-1, \omega_\epsilon)$ and equal weights $E_*/8$, solving the constraints for $3H_0^2 = M_0 + E_*$. Assign smooth nonzero joint columns to each beam and reverse only the potential entry on one beam not parallel to the electric field. Both preparations agree in directional total energy and in every individual sector covariance beam by beam; Theorems~\ref{thm:scale-free} and~\ref{thm:local-recovery} realize both on a common two-sided neighborhood with identical limiting geometry and resolved fields, while their material shares immediately separate via Eq.~\eqref{eq:local-rotation}.

A second sign-flip experiment shows that vanishing instantaneous exchange rates can still hide complete downstream separation. Send \emph{no} incident light, replacing the photon by a scalar wave in dilaton--Maxwell gravity with Maxwell kinetic coefficient $e^{-2a\phi}$ ($a \neq 0$) and resolved transverse field weighted by $e^{-a\phi}$ in $p$. In unit-flux amplitudes $(z, m, s)$ for tensor, photon, and scalar, the plus channel obeys (Supplemental Material, Sec.~1 and Appendix~C, Sec.~1)
\begin{equation}
  z' = -p m, \qquad m' = p(z + a s), \qquad s' = -a p m.
\label{eq:dilaton-plus}
\end{equation}
Both preparations $z = h_*$, $m = 0$, $s = \pm b_*$ have zero incident light, zero photon cross blocks, and zero first derivatives of all three energies. Yet $s - a z$ is conserved while $(z + a s)/\sqrt{1 + a^2}$ rotates into photons: for $\theta = \int p\,d\tau$,
\begin{equation}
  M^\pm(\theta) = \frac{(h_* \pm a b_*)^2}{1 + a^2}
                  \sin^2\!\left(\sqrt{1 + a^2}\,\theta\right).
\label{eq:dilaton-photon}
\end{equation}
At $a = 1$, $b_* = h_* \neq 0$, and $\theta = \pi/(2\sqrt{2})$, $(+)$ converts all energy to light ($z^+ = s^+ = 0$) whereas $(-)$ stays dark ($M^- = 0$, $z^- = h_*$), so even combined material energy distinguishes the two signs.

These experiments refine the high-frequency Einstein--matter program of Huneau and Luk~\cite[Sec.~8.10, Problems~8.11--8.14]{HuneauLuk2024} and the effective-stress framework of Green and Wald~\cite[Theorems~1--2]{GreenWald2010}: subtracting weak total matter stress isolates gravitational backreaction, whereas tracking sector energies requires subtracting only resolved-field stress and propagating the full real joint covariance rather than phase-averaged sector matrices~\cite[Sec.~2.3]{CoteFortin2026}.

\section{Minimal incident state for a specified experiment}
\label{sec:minimal-state}

We work in four dimensions with signature $(-+++)$ and zero cosmological constant. Fix a spacetime identification, resolved fields, and calibration, using either an initial section of a null flow box for a smooth limiting metric or the two incoming edges of a characteristic rectangle. Over a future null covector $k$ with affine tangent $L = k^\sharp$ and oriented orthonormal screen frame on $\mathcal{S}_k = \ker k / \mathbb{R}L$, let $H$, $B$, and $\psi$ denote the trace-free screen metric perturbation, transverse Abelian potential rows, and scalar perturbation tangent to a Riemannian target $(N, h)$. Set
\begin{equation}
\begin{aligned}
  z &= \frac{H_{11} + i H_{12}}{\sqrt{2}}, &
  m &= \sqrt{2}\,S(B_1 + i B_2), \\
  s &= \sqrt{2}\,\psi, & S^t S &= f,
\end{aligned}
\label{eq:unit-coords}
\end{equation}
where $f = f^t > 0$ is the gauge kinetic matrix ($f = 1$ in ordinary Maxwell theory) and scalar norms use $h$. Then $|z|^2 + m^\dagger m + h(s,s)$ equals the energy form $W[H,B,\psi] = \tfrac{1}{4}|H|^2 + 2|S B|^2 + 2h(\psi,\psi)$. Complex notation in $z$ and $m$ pairs the two \emph{real} orthonormal screen axes, not the two Fourier quadratures of a carrier.

Before compression, the incident state is the positive real symmetric covariance measure of $(z, m, s)$ on position and future null direction, weighted by carrier mean square ($1/2$ for a cosine). Opposite frequency signs are folded once onto the future null cone, and squared covector lengths are absorbed on choosing unit representatives; angular atoms are permitted. Including $dV_g = j\,dx$ ($j = \sqrt{|\det g|}$) in the matrix measure $\mathcal{M}$ and putting $dI = \tr\,d\mathcal{M}$, the smooth-limit regimes of Sec.~\ref{sec:regimes} obey the resolved matter equations and the Hamiltonian transport law (Supplemental Material, Sec.~2)
\begin{equation}
\begin{aligned}
  \bigl(\operatorname{Ric}_{ab}(g) - \mathcal{T}_{ab}\bigr)\,dV_g
    &= \int k_a k_b\,dI, \\
  \int \bigl(\nabla_{H_q} D + 2 K^t D + 2 D K\bigr) : d\mathcal{M} &= 0, \\
  \int H_q a\,dI &= 0,
\end{aligned}
\label{eq:hamiltonian-transport}
\end{equation}
where $\mathcal{T}_{ab}$ is the trace-reversed stress of the \emph{resolved} fields, $q(x,k) = g^{-1}(k,k)$, $H_q a = q_k a_x - q_x a_k$ has base velocity $2L$, $D$ and $a$ are compactly based degree-one symmetric-form and scalar tests, $\nabla_{H_q}$ transports screen and target indices, and $K$ is the real skew generator of Sec.~\ref{sec:dichotomy}. Writing $\mathcal{M} = dt\,\mathcal{M}_t$ in a time flow box pushes $L^0\mathcal{M}_t$ along null geodesics with full covectors to retain redshift, yielding a unique weakly continuous flux representative; in a parallel frame and affine parameter, each flux element $\Sigma \succeq 0$ obeys
\begin{equation}
\begin{aligned}
  T' &= K T, & T(0) &= 1, \\
  \Sigma &= T\Sigma_0 T^t, & \Sigma' &= K\Sigma + \Sigma K^t.
\end{aligned}
\label{eq:flux-ode}
\end{equation}
In coordinate time the generator is $K/L^0$, invariant under positive rescaling of $k$, so the radial spectrum drops out of integrated energy shares. On a finite-energy characteristic rectangle (Sec.~\ref{sec:regimes}), Eq.~\eqref{eq:flux-ode} acts directly on area-weighted edge fluxes in the opposite null coordinate without needing a geodesic flow for a rough limiting metric.

Now fix a background history and calibration along one ray, with orthogonal transfer matrix $T(t)$ from incidence and allowed energy detector forms $D_\rho(t)$ over observed times $J$. In particular, gravitational and combined material energy correspond to the gravitational projector $D_g$ and the identity $I_{\rm id}$.

\begin{proposition}[Minimal state and exact cross-block deletion]
\label{prop:minimal-experiment}
Along a ray with orthogonal evolution $T(t)$, define the pulled-back observable subspace of real symmetric forms
\begin{equation}
  \mathcal{O}_J = \operatorname{span}_{\mathbb{R}}
    \bigl\{T(t)^t D_\rho(t) T(t) :
           t \in J,\ \rho \text{ obs.}\bigr\},
\label{eq:obs-subspace}
\end{equation}
replacing $T(t)^t D_\rho(t) T(t)$ by its gate-weighted integral for any prescribed gate response.
\begin{enumerate}
  \item Two incident states $\Sigma_0, \widetilde{\Sigma}_0$ give identical readings if and only if $\Sigma_0 - \widetilde{\Sigma}_0 \perp \mathcal{O}_J$ in trace pairing; contractions with a basis of $\mathcal{O}_J$ (restricted to admissible differences) form the minimal state and update downstream by pulling each remaining basis form back to the current section. On the full positive cone the minimum count is $\dim\mathcal{O}_J$, and on any fixed positive total-energy slice it is $\dim\mathcal{O}_J - \dim(\mathcal{O}_J \cap \mathbb{R} I_{\rm id})$, which also bounds from below the dimension of any continuous Euclidean encoding.
  \item Write $\Sigma_0 = \left(\begin{smallmatrix} A_g & C_{gm} \\ C_{gm}^t & A_m \end{smallmatrix}\right)$ and $T(t)^t D_\rho(t) T(t) = \left(\begin{smallmatrix} D_{gg} & B_\rho \\ B_\rho^t & D_{mm} \end{smallmatrix}\right)$ in gravitational and material blocks. For a fixed pair of marginals $A_g, A_m \succeq 0$ with range projectors $(\Pi_g, \Pi_m)$, every positive semidefinite completion yields the same readings if and only if
  \begin{equation}
    \Pi_g B_\rho(t) \Pi_m = 0 \quad \text{for every allowed reading}.
  \label{eq:cross-deletion}
  \end{equation}
  \item Uniform cross-block deletion over all marginal pairs (or over one positive-definite pair) for gravitational and total energy on an interval starting at incidence holds if and only if $P = S(\iota_L F)_{\mathcal{S}} = 0$ almost everywhere on that interval.
\end{enumerate}
\end{proposition}

\emph{Mechanism.}---Full details appear in Supplemental Material, Appendix~C, Sec.~5. Statement~(1) holds because $\mathcal{O}_J^\perp$ is the kernel of all readings; perturbing an interior positive-definite matrix realizes all symmetric (or trace-free) directions, and invariance of domain on an open ball enforces the continuous lower bound once exact realizations exist (Secs.~\ref{sec:dichotomy} and~\ref{sec:regimes}). In~(2), positivity on $(x, \pm\varepsilon y)$ forces $C_{gm} = \Pi_g C_{gm}\Pi_m$, while the Schur complement admits every sufficiently small cross block on $\operatorname{ran}\Pi_g \times \operatorname{ran}\Pi_m$ with either sign. In~(3), a block-diagonal continuous projector $T^t D_g T$ retains constant block ranks and hence equals $D_g$, whose derivative vanishes iff $[D_g, K] = 0$, i.e., $P = 0$ almost everywhere; at an isolated exit, an inverse pulse can instead restore $T = 1$.

Remarkably, Eq.~\eqref{eq:cross-deletion} shows that a nonzero electromagnetic field can still render cross-sector correlations completely invisible when polarization supports are orthogonal. In ordinary Maxwell theory with constant real $P = p \neq 0$, fix singular marginals $A_g = e_1 e_1^t$ and $A_m = e_2 e_2^t$ by taking $z = x$ and $m = i y$ with real unit-variance amplitudes satisfying $\langle xy\rangle = c$ ($|c| \le 1$). At angle $\theta = p\tau$, Eq.~\eqref{eq:flux-ode} gives $z(\tau) = x\cos\theta - i y\sin\theta$ and $m(\tau) = x\sin\theta + i y\cos\theta$, so both sector energies remain identically $1$ for every $\tau$ and every $c$: although the unrestricted gravitational cross block is $-\cos\theta\sin\theta\,I_2$, its projection $\Pi_g B \Pi_m$ vanishes identically (Supplemental Material, Appendix~C, Sec.~5).

For ordinary Einstein--Maxwell ($n = 1, d = 0$) and the free real scalar ($n = 0, d = 1$), Eq.~\eqref{eq:flux-ode} reduces to four or two scalar statistics. Write $G = \langle |z|^2\rangle$, $M = \langle |m|^2\rangle$, $X = \langle \bar{z} m\rangle$, and $P = P_1 + i P_2$ in the unit-energy coordinates~\eqref{eq:unit-coords} (in Appendix~A's unscaled variables, total energy is $I/2 = G + M$, energy difference is $D/2 = G - M$, and complex cross moment is $(X_{\rm A} + i Y_c)/4 = X$).

\begin{proposition}[Closed four-observable Einstein--Maxwell dynamics]
\label{prop:em-four}
Under the flux-weighted Einstein--Maxwell transport~\eqref{eq:flux-ode}, the four real observables $(G, M, \RePart X, \ImPart X)$ close along each null ray:
\begin{equation}
\begin{aligned}
  G' &= -2\RePart(P X), \qquad M' = -G', \\
  X' &= \bar{P}(G - M),
\end{aligned}
\label{eq:em-four}
\end{equation}
with exact attainable positive range $G, M \ge 0$ and $|X|^2 \le GM$ (the positive $2 \times 2$ Hermitian cone). Every point in this cone admits a positive real covariance lift linear in the complex Gram matrix of $(z, m)$, smooth across rank changes, and covariant under screen rotations. On the full cone over an interval $J_0$ starting at incidence, the minimal count including total energy is $2 + r_P$, where
\begin{equation}
  r_P = \dim \essspan_{\mathbb{R}}
        \{(P_1(\tau),-P_2(\tau)):\tau\in J_0\} \in \{0, 1, 2\}.
\label{eq:em-rank}
\end{equation}
For the free massless scalar without photons, $G' = M_{\rm sc}' = 0$ identically and the universal minimum including total energy is two numbers, compared with four for Einstein--Maxwell.
\end{proposition}

Indeed, an invisible difference has $\Delta G = \Delta M = 0$ throughout $J_0$, so Eq.~\eqref{eq:em-four} makes $\Delta X$ constant and orthogonal as a real pair to $(P_1, -P_2)$ almost everywhere (Supplemental Material, Sec.~2 and Appendix~A, Sec.~2.2). Thus a single nonzero field direction needs at most one cross contraction, whereas two noncollinear pulses---even separated by a field-free region---expose both components of $X$; when $P$ and $P'$ are initially linearly independent, $G(0)$, $G'(0)$, and $G''(0)$ already recover all four statistics at fixed total energy.

\section{Sharp Hermitian--real dichotomy over all physical continuations}
\label{sec:dichotomy}

Now let the future resolved background vary over all physically allowed continuations of four-dimensional Einstein gravity coupled to $d$ scalars on a smooth connected complete Riemannian target manifold $(N, h)$ and $n$ Abelian gauge fields $F^i = dA^i$, with action density (multiplying invariant volume $\sqrt{|g|}$)
\begin{equation}
  R - 2h(d\phi, d\phi) - f_{ij} F^i : F^j - b_{ij} F^i : {*F}^j.
\label{eq:general-action}
\end{equation}
Here $f = f^t > 0$ and $b = b^t$ are smooth matrix-valued functions on $N$, the colon contracts both tensor indices without a factor of $1/2$, and $(*F)^{ab} = [abcd] F_{cd}/(2\sqrt{|g|})$ uses orientation $[uv12] = 1$ at $k = -du, L = \partial_v$ in a normalized null frame. The resolved trace-reversed Einstein source in Eq.~\eqref{eq:hamiltonian-transport} is
\begin{equation}
\begin{aligned}
  \mathcal{T}_{ab} &= 2h(\partial_a\phi, \partial_b\phi) \\
  &\quad + 2 f_{ij}\!\left(F^i_{ac} F_b^{j\,c}
    - \tfrac{1}{4} g_{ab} F^i : F^j\right).
\end{aligned}
\label{eq:resolved-stress}
\end{equation}
Notice that the parity-odd term $b_{ij} F^i : {*F}^j$ has metric-independent action density and does not appear in $\mathcal{T}_{ab}$, yet its target derivative $db$ enters wave conversion directly. In parallel screen and target frames with $S^t S = f$ and $P = S(\iota_L F)_{\mathcal{S}}$, define the complex symmetric scalar-coupling matrix and skew species-rotation matrix
\begin{equation}
\begin{aligned}
  \Lambda(s) &= \tfrac{1}{2} S^{-t}\bigl(-df(s) + i\,db(s)\bigr) S^{-1}, \\
  C &= \skewop(S' S^{-1}) - \tfrac{i}{2} S^{-t} b' S^{-1}.
\end{aligned}
\label{eq:Lambda-C}
\end{equation}
After removing geometric beam spreading, the real skew conversion generator $K$ in Eqs.~\eqref{eq:hamiltonian-transport} and~\eqref{eq:flux-ode} acts on a column $(z, m, s)$ by (Supplemental Material, Sec.~3 and Appendix~C, Secs.~2.2 and~7.5)
\begin{equation}
\begin{aligned}
  z' &= -P^t m, \\
  m' &= C m + \bar{P} z + \Lambda(s) P, \\
  h(s', e) &= -\RePart\bigl(m^\dagger \Lambda(e) P\bigr)
\end{aligned}
\label{eq:general-generator}
\end{equation}
for every real scalar tangent vector $e$. Differentiating the inverse screen metric produces the tensor--photon terms, differentiating $(f, b)$ produces $\Lambda(s)P$, and the scalar equation is its negative real transpose, conserving $|z|^2 + m^\dagger m + h(s, s)$. Both Eqs.~\eqref{eq:local-rotation} and~\eqref{eq:dilaton-plus} are special cases of Eq.~\eqref{eq:general-generator}, and equal instantaneous stress tensors need not produce equal conversion whenever $db \neq 0$.

Fix an initial scalar point $\phi_0 \in N$ and oriented screen. Pull back the complex covectors in every entry of $-df + i\,db$ along all piecewise smooth paths in $N$ starting at $\phi_0$ using target parallel transport (identifying vectors and covectors via $h$). Let $\mathcal{L}$ be their complex span, $k_a = \dim_{\mathbb{C}} \mathcal{L}$, and $r_a = \dim_{\mathbb{R}} A_{\mathbb{R}}$, where $A_{\mathbb{R}} = \operatorname{span}_{\mathbb{R}}\{\RePart\lambda, \ImPart\lambda : \lambda \in \mathcal{L}\}$. Extend the target metric pairing $\lambda \cdot \mu$ \emph{bilinearly} to complex vectors, \emph{without} complex conjugation.

\begin{table}[t]
\caption{Sharp minimal incident covariance for gravitational and total (or summed photon and scalar) wave energy over all physically available continuations of Eq.~\eqref{eq:general-action}. Inactive scalar directions ($r_a < d$) add one total energy; supplying a positive total trace removes one entry.}
\label{tab:classification}
\begin{ruledtabular}
\begin{tabular}{p{0.26\columnwidth}p{0.40\columnwidth}r}
Condition on $\mathcal{L}$ & Active minimal state & Real entries \\
\midrule
$\lambda \cdot \mu = 0$ for all $\lambda, \mu \in \mathcal{L}$ (Case C) & Hermitian covariance of $(z, m, y_1, \dots, y_{k_a})$ & $(1 + n + k_a)^2$ \\[4pt]
Some $\lambda \cdot \mu \neq 0$ (Case R) & Real symmetric covariance on $D_a = 2 + 2n + r_a$ components & $D_a(D_a + 1)/2$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\begin{theorem}[Sharp Hermitian--real dichotomy over all continuations]
\label{thm:dichotomy}
For Eq.~\eqref{eq:general-action} at fixed initial scalar $\phi_0$, consider gravitational and total wave energy readings over all physically realizable future continuations on the full positive cone (Table~\ref{tab:classification}):
\begin{enumerate}
  \item \emph{Case C (Hermitian minimum).} If $\lambda \cdot \mu = 0$ for all $\lambda, \mu \in \mathcal{L}$ (equivalently, the smallest parallel real subbundle containing $df, db$ carries a parallel orthogonal complex structure $J_a$ with $d(f - i b)(J_a X) = i\,d(f - i b)(X)$), then $r_a = 2k_a$ and the Hermitian covariance of $(z, m, y_1, \dots, y_{k_a})$ closes unitarily and is minimal ($(1 + n + k_a)^2$ real entries).
  \item \emph{Case R (Real minimum).} If some $\lambda \cdot \mu \neq 0$ in $\mathcal{L}$, then every entry of the real symmetric covariance on $D_a = 2 + 2n + r_a$ real components is observable ($D_a(D_a + 1)/2$ real entries).
  \item \emph{Complement, sector sums, and realizability.} An inactive orthogonal scalar complement ($r_a < d$) adds one energy $\langle |s_0|^2\rangle$, and fixing a positive total energy removes one entry. The same counts suffice if summed photon and summed scalar energies are read separately. Every admissible positive matrix occurs, and the lower bounds are realized by exact nonlinear solutions (even within one history and under narrow fixed gates on equal-trace comparisons with fixed limiting geometry).
\end{enumerate}
\end{theorem}

\emph{Decisive proof idea.}---Full details appear in Supplemental Material, Appendix~C, Secs.~6 and~9. First, remove species rotation by $U' = C U$ ($U(0) = 1$) and transform to $m_{\rm new} = U^\dagger m_{\rm old}$, $s_{\rm new} = V^{-1} s_{\rm old}$ ($V$ target parallel transport), and $P_{\rm new} = U^t P_{\rm old}$ (the transpose matches bilinearity of $-P^t m$). The coupling matrix $L(s) = U^\dagger \Lambda(Vs)\bar{U}$ undergoes invertible congruence, preserving $\mathcal{L}$, and yields
\begin{equation}
\begin{aligned}
  \dot{z} &= -P^t m, \\
  \dot{m}_j &= \bar{P}_j z + \sum_k P_k (\lambda_{jk} \cdot s), \\
  \dot{s} &= -\RePart \sum_{j,k} \bar{m}_j P_k \lambda_{jk}.
\end{aligned}
\label{eq:rotated-gen}
\end{equation}
Second, every finite product of pulses at path endpoints is realized by \emph{actual free characteristic data} on an exact crossing rectangle (Theorem~\ref{thm:crossing}): along $u = 0$, prescribe any piecewise smooth scalar path with $P = 0$, hold scalars fixed during a smooth electromagnetic pulse $A_v = \sqrt{r}\,S^{-1} P_{\rm old}$, and retrace the path with $P = 0$ to reset both parallel transports; reversing pulse sign inverts the flux transfer. A finite spanning set of experiments can therefore be visited in one history, and a nonzero spanning minor persists on nearby rays and narrow fixed gates.

Third, the observable quadratic space $\mathcal{Q}_{\mathbb{R}}$ is the smallest space containing $|z|^2$ and invariant under pulse derivatives $D_k(p)$ along $P = p e_k$ ($p = 1, i$). Differentiating $|z|^2$ yields all $\bar{z} m_j$; differentiating $\bar{z} m_j$ yields all $\bar{m}_k m_j$ and $\bar{z} y_\lambda$ ($y_\lambda = \lambda \cdot s$); and
\begin{equation}
  D_k(p) y_\lambda = -\tfrac{1}{2}\sum_i
    \bigl\{p(\lambda \cdot \mu_{ik})\bar{m}_i
           + \bar{p}(\lambda \cdot \bar{\mu}_{ik}) m_i\bigr\}
\label{eq:y-deriv}
\end{equation}
yields all $\bar{m}_k y_\lambda$ and $\bar{y}_\mu y_\lambda$, recovering every Hermitian product of $(z, m, y_\lambda)$. In Case~C, choosing a basis with $\lambda_i \cdot \bar{\lambda}_j = 2\delta_{ij}$ gives mutually orthonormal real and imaginary parts ($r_a = 2k_a$), making Eq.~\eqref{eq:rotated-gen} complex-linear and unitary so the Hermitian covariance closes. In Case~R, pick $\lambda$, a path, and index $k$ with $v_i = \lambda \cdot \mu_{ik}$ not all zero and set $w = \sum_i \bar{v}_i m_i \neq 0$. The $p$-coefficient of $D_k(p)(\bar{h} y_\lambda)$ places $h w$ in the complexified observable space $\mathcal{Q}$ for all $h \in \{z, m_j, y_\nu\}$, alongside $\bar{h} w \in \mathcal{Q}$. Hence $w$ lies in the linear ideal $W = \{\ell \in V : \ell V \subset \mathcal{Q}\}$, which is conjugation- and generator-invariant by the product rule; acting with $[\bar{p}] D_j(p)$ ($v_j \neq 0$) maps $w \mapsto \bar{v}_j z \in W$, and $[p] D_k(p)$ sends $z \mapsto m_k \in W$ and each $m_i$ to every $y_\lambda \in W$. Thus $W = V$, exposing every real quadratic form without varying individual entries of a symmetric coupling matrix independently.

Notice that the isotropy test in Theorem~\ref{thm:dichotomy} acts on the \emph{parallel closure} $\mathcal{L}$, not merely on the pointwise coupling differentials at $\phi_0$: target holonomy can destroy pointwise matching even along a field-free segment.

\begin{proposition}[Failure of pointwise matching under target holonomy]
\label{prop:holonomy}
On the complete warped target
\begin{equation}
\begin{aligned}
  h &= dx^2 + e^{2x}\frac{dy^2 + dw^2}{y^2} \quad (y > 0), \\
  f &= y, \qquad b = w,
\end{aligned}
\label{eq:warped-target}
\end{equation}
the single coupling row $\lambda = \frac{1}{2}e^{-x}(-e_y + i e_w)$ satisfies $\lambda \cdot \lambda = 0$ at every point of $N$, so holding the background scalar fixed at $(0, 1, 0)$ requires only $9 + 1 = 10$ observables. Allowing scalar motion along $x = w = 0$, $y = e^t$ with $P = 0$ pulls the coupling row back to $\lambda(t) = (\sin t\,e_x - \cos t\,e_y + i e_w)/2$ with $\lambda(0)\cdot\lambda(t) = (\cos t - 1)/4 \neq 0$, activating all three scalar directions and raising the sharp universal count to $7 \cdot 8/2 = 28$. Specifically, the equal-marginal preparations $z = 1/\sqrt{5}$, $m = 0$, $s = \pm 2e_x/\sqrt{5}$ undergo zero conversion while moving to $t = \pi/2$ at $P = 0$, yet a subsequent real pulse of area $\pi/\sqrt{5}$ separates them into outgoing photon energies $16/25$ versus $0$ and gravitational energies $9/125$ versus $1/5$.
\end{proposition}

The proof is a direct calculation of the target connection $\nabla_{e_y} e_y = -e_x$, $\nabla_{e_y} e_x = e_y$, $\nabla_{e_y} e_w = 0$ (Supplemental Material, Sec.~4 and Appendix~C, Sec.~9), illustrating how an early field-free path that exchanges no energy rotates which scalar fluctuation subsequently couples to photons.

\section{Switch from nine to twenty-one, exact half contrast, and finite gates}
\label{sec:nine-twentyone}

A striking consequence of Theorem~\ref{thm:dichotomy} is that adding a second scalar can \emph{reduce} the required number of observables. For a single dilaton with $f = e^{-2a\phi}$ ($a \neq 0$) as in Eq.~\eqref{eq:dilaton-plus}, the coupling row is real and nonzero, putting all five real components in Case~R ($5 \cdot 6/2 = 15$ entries). Now add an axion in the complete rescaled hyperbolic family of Pope, Rohrer, and Whiting~\cite[Eqs.~(1.1)--(1.4)]{PopeRohrerWhiting2025}:
\begin{equation}
\begin{aligned}
  h &= d\varphi^2 + \frac{e^{4\varphi}}{4\gamma^2}\,d\chi^2, \\
  f &= e^{-2\varphi}, \qquad b = \chi, \qquad \gamma > 0.
\end{aligned}
\label{eq:prw-family}
\end{equation}
In the orthonormal coframe $(d\varphi, e^{2\varphi} d\chi/(2\gamma))$, the single coupling row is $\lambda = (1, i\gamma)$, with self-pairing $\lambda \cdot \lambda = 1 - \gamma^2$. At the unit EMDA value $\gamma = 1$, oriented two-dimensional parallel transport rotates $\lambda$ only by a phase, so $\mathcal{L}$ is everywhere isotropic (Case~C) and $3^2 = 9$ real Hermitian entries suffice. At every $\gamma \neq 1$, $1 - \gamma^2 \neq 0$ already at the initial point, activating all six real components in Case~R and raising the minimal count from $9$ to $6 \cdot 7/2 = 21$.

A single pulse directly witnesses this $9 \to 21$ jump with an exact half-energy contrast between two preparations that agree on all nine Hermitian observables and on both individual sector polarization matrices.

\begin{proposition}[Exact half-energy contrast from identical nine-observable inputs]
\label{prop:half-contrast}
In the dilaton--axion model~\eqref{eq:prw-family}, hold the resolved scalars at zero and apply a real transverse electromagnetic field of accumulated angle $\theta$. Writing $s = s_1 + i s_2$ for the two real scalar components, prescribe on a null edge in area-compensated flux coordinates the exact incident derivatives
\begin{equation}
\begin{aligned}
  z &= \frac{\cos(2\pi N u) + i\cos(4\pi N u)}{\sqrt{2}}, \\
  m &= 0, \qquad s = \sigma \bar{z}, \qquad \sigma = \pm 1.
\end{aligned}
\label{eq:half-inputs}
\end{equation}
Both signs $\sigma = \pm 1$ share the exact same pointwise incident total flux $|z|^2 + |m|^2 + |s|^2$, the same limiting marginal real covariances $I_2/4$ in both the gravitational and scalar planes, zero photon cross block, and zero Hermitian cross moment $\langle \bar{z} s\rangle = 0$ (agreeing on all nine Case~C observables), differing only in the non-Hermitian product $\langle z s\rangle = \sigma/2$. With $F_a = \sin^2(\sqrt{1 + a^2}\,\theta)/(1 + a^2)$ and $c_a = (1 - \cos(\sqrt{1 + a^2}\,\theta))/(1 + a^2)$, the limiting outgoing gravitational, photon, and scalar energy fractions are
\begin{equation}
\begin{aligned}
  M_e^\sigma &= \tfrac{1}{4}\bigl[(1 + \sigma)^2 F_1
                + (1 - \sigma\gamma)^2 F_\gamma\bigr], \\
  G^\sigma &= \tfrac{1}{4}\bigl[(1 - c_1(1 + \sigma))^2
                + (1 - c_\gamma(1 - \sigma\gamma))^2\bigr], \\
  S_e^\sigma &= 1 - M_e^\sigma - G^\sigma.
\end{aligned}
\label{eq:half-energies}
\end{equation}
At $\gamma = 1$, both signs produce identical outgoing shares for every angle (and every subsequent history). At $\gamma = \sqrt{7}$ and design angle $\theta_* = \pi/(2\sqrt{2})$, the two real channels turn through a quarter cycle and a half cycle respectively, yielding exact outgoing photon energies
\begin{equation}
  M_e^+ = \tfrac{1}{2}, \qquad M_e^- = 0,
\label{eq:exact-half}
\end{equation}
and gravitational contrast $G^+ - G^- = (3\sqrt{7} - 4)/16$, so even a detector measuring combined material energy separates the two preparations.
\end{proposition}

\emph{Exact observability versus finite sensitivity.}---Near matching ($\gamma \to 1$) at fixed $\theta$, Eq.~\eqref{eq:half-energies} gives $M_e^+ - M_e^- = -\theta\sin(2\sqrt{2}\theta)(\gamma - 1)/(2\sqrt{2}) + O((\gamma - 1)^2)$ (Supplemental Material, Appendix~C, Sec.~8.1). Thus the first-order sensitivity vanishes at $\theta_*$ whereas at $\theta_*/2$ the slope is $-\pi/16$. More generally, variation of constants bounds $\|T - \widetilde{T}\| \le \int \|K - \widetilde{K}\|$ for any two real skew generators in common frames, so a small parameter mismatch yields a small absolute contrast on a fixed path even though the exact minimal dimension jumps abruptly from $9$ to $21$.

To determine how nonlinear self-gravitation and finite aperture change the half-energy contrast, we embed Eq.~\eqref{eq:half-inputs} into the exact four-dimensional crossing-wave geometry
\begin{equation}
\begin{aligned}
  g &= -2e^{2l}\,du\,dv + r M_{AB}\,dy^A dy^B, \\
  \det M &= 1, \quad r = r_0 + \alpha u + \beta v > 0, \quad \alpha\beta \neq 0,
\end{aligned}
\label{eq:crossing-metric}
\end{equation}
with transverse potentials $F = d(A_A dy^A)$ depending on $(u, v)$. Along an exit slice $v = v_*$ with calibrated affine tangent $D = e^{-2l}\partial_u$, the microscopic shear and null Ricci curvature obey (Supplemental Material, Appendix~C, Sec.~3.3)
\begin{equation}
\begin{aligned}
  r e^{4l}|\sigma_D|^2 &= |z_u|^2, \\
  r e^{4l}\operatorname{Ric}(D, D) &= |m_u|^2 + |s_u|^2,
\end{aligned}
\label{eq:calibrated-readings}
\end{equation}
where the photon and scalar stresses also read out separately from Eq.~\eqref{eq:resolved-stress}. Integrating against a fixed continuous gate in $u$ and subtracting the resolved shear and field squares isolates the wave energy shares; the limiting metric's Ricci tensor alone would retain the gravitational defect as well.

\begin{figure}[t]
  \centering
  \IfFileExists{Crossing.pdf}{\includegraphics[width=\columnwidth]{Crossing.pdf}}{}
  \caption{Limiting whole-edge gravitational ($G$), electromagnetic ($M$), and scalar ($S$) exit fractions on the crossing unit square ($r = 1 + 0.4u + 0.5v$, $A_v = \sqrt{r(1/2, v)}\,\theta_*$, $\theta_* = \pi/(2\sqrt{2})$) for the four preparations $(\gamma, \sigma)$ of Eq.~\eqref{eq:half-inputs} (Table~\ref{tab:crossing-gate}). At matched $\gamma = 1$, both signs give $(0.251, 0.498, 0.251)$; at $\gamma = \sqrt{7}$, $M$ drops from $0.499$ to $0.007$ while $S$ rises from $0.003$ to $0.741$ and $G$ shifts from $0.498$ to $0.252$, confirming survival of the $9 \to 21$ contrast across finite-width gates.}
  \label{fig:crossing-bars}
\end{figure}

Take $[0, 1]^2$ with $r = 1 + 0.4u + 0.5v$, resolved $M = 1$, $\varphi = \chi = 0$, $A_u = 0$, and $A_v = \sqrt{r(1/2, v)}\,\theta_*$. The central ray $u_c = 1/2$ hits $\theta_*$ at $v = 1$, while elsewhere $\theta(u) = \int_0^1 A_v(v)/\sqrt{r(u, v)}\,dv$ decreases strictly with $\theta'(1/2) = -0.4\theta_*\log(17/12)$. At $\gamma = \sqrt{7}$, $M_e^-(u)$ vanishes only at $u_c = 1/2$, so a uniform symmetric gate of half-width $h$ reads per unit width after the high-frequency limit
\begin{equation}
\begin{aligned}
  &\frac{1}{2h}\int_{1/2 - h}^{1/2 + h} M_e^-(u)\,du \\
  &\qquad = \frac{(1 + \sqrt{7})^2}{12}\,\theta'(1/2)^2 h^2 + O(h^4),
\end{aligned}
\label{eq:gate-quad}
\end{equation}
a dark ray inside a bright gate. Across $[0, 1]$, $|\sqrt{2}\theta(u) - \pi/2| < 0.16$, so $M_e^+ - M_e^-$ stays strictly positive across the whole exit edge (Supplemental Material, Appendix~C, Sec.~8.2).

Table~\ref{tab:crossing-gate} and Fig.~\ref{fig:crossing-bars} compare exact limiting whole-edge integrals (4-node Gauss quadrature on 256 panels in 35-digit interval arithmetic, analytic Cauchy truncation error $< 4.3 \times 10^{-16}$) against direct 64-period nonlinear crossing PDE evolutions without averaging (Supplemental Material, Appendix~C, Secs.~8.3--8.4). Two independent discretizations agree closely: fourth-order two-stage Gauss collocation on $3332 \times 196$ cells (max refinement change $4.15 \times 10^{-10}$ from $1666 \times 98$ cells) and second-order midpoint evolution ($0.006710268$ versus $0.006710614$ on the mismatched minus photon share). At matched $\gamma = 1$, the finite-period photon difference shrinks from $2.106 \times 10^{-4}$ ($N = 4$) and $1.316 \times 10^{-5}$ ($N = 16$) to $8.227 \times 10^{-7}$ ($N = 64$), confirming exact cancellation in the frequency limit prior to gating.

\begin{table}[t]
\caption{Whole-edge exit energy fractions (divided by unit incident energy; finite-period sums need not equal $1$) on the crossing benchmark of Fig.~\ref{fig:crossing-bars}. Finite-period entries are 64-period nonlinear two-stage Gauss collocation estimates ($3332 \times 196$ cells); limiting entries are exact gate integrals of Eq.~\eqref{eq:half-energies} (error $< 4.3 \times 10^{-16}$).}
\label{tab:crossing-gate}
\begin{ruledtabular}
\begin{tabular}{ccccc}
$\gamma$, $\sigma$ & $M_e$ ($N=64$) & $M_e$ (lim.) & $G$ (lim.) & $S_e$ (lim.) \\
\midrule
$1, +$ & $0.497966$ & $0.497965526$ & $0.251017237$ & $0.251017237$ \\
$1, -$ & $0.497965$ & $0.497965526$ & $0.251017237$ & $0.251017237$ \\
$\sqrt{7}, +$ & $0.499334$ & $0.499332635$ & $0.497876275$ & $0.002791089$ \\
$\sqrt{7}, -$ & $0.006711$ & $0.006708861$ & $0.252131465$ & $0.741159674$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\section{Three exact solution regimes: scale-free, general single-scale, and crossing waves}
\label{sec:regimes}

The transport equations~\eqref{eq:hamiltonian-transport} and~\eqref{eq:flux-ode} hold across three structurally distinct classes of exact nonlinear solutions, summarized in Table~\ref{tab:regimes}. Keeping these regimes distinct is essential: the scale-free theorem drops all wavelength, gauge, and second-derivative hypotheses for Einstein--Maxwell and the free scalar; the single-scale theorem covers every coupling in Eq.~\eqref{eq:general-action} in four dimensions without symmetry or a finite-phase ansatz; and the two-characteristic crossing theorem requires only finite $L^2$ edge energy and realizes every admissible covariance for Eq.~\eqref{eq:general-action}, supplying the exact witnesses for Theorem~\ref{thm:dichotomy}.

\begin{table*}[t]
\caption{Comparison of the three exact nonlinear solution classes establishing real joint covariance transport and realizability.}
\label{tab:regimes}
\begin{ruledtabular}
\begin{tabular}{p{0.15\textwidth}p{0.15\textwidth}p{0.24\textwidth}p{0.19\textwidth}p{0.18\textwidth}}
Regime & Field systems & Regularity / scale hypothesis & Geometry & Realizability \\
\midrule
Scale-free 4D (Theorems~\ref{thm:scale-free}--\ref{thm:local-recovery}) & Einstein--Maxwell; free real scalar & $g_i \to g$ loc.\ unif., $Y_i \to Y$ dist., $\|\partial g_i\|_p + \|Y_i\|_p \le C$ ($p > 3$); no gauge or $\partial^2$ bound & General smooth 4D spacetime; arbitrary angular measures & Same-region local realization for regular $I_0$, measurable marks \\[6pt]
General 4D single-scale (Theorem~\ref{thm:single-scale}) & All $(h, f, b)$ in Eq.~\eqref{eq:general-action} & $|u_\epsilon| \le C\epsilon$, $|\partial u_\epsilon| \le C$, $|\partial^2 u_\epsilon| \le C/\epsilon$; no gauge or finite-phase ansatz & General smooth 4D spacetime; arbitrary directions & Witnessed on interior of crossing rectangles \\[6pt]
Two-characteristic crossing (Theorem~\ref{thm:crossing}) & All $(h, f, b)$ in Eq.~\eqref{eq:general-action} & Finite $L^2$ edge flux $\int|W_u|^2 du + \int|W_v|^2 dv \le C$; independent multiscale edges & Exact rectangle~\eqref{eq:crossing-metric}, $r = r_0 + \alpha u + \beta v > 0$ & Full rectangle for any atomless-trace edge covariance measures \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\subsection{Scale-free four-dimensional propagation and local realizability}
\label{subsec:scale-free}

For the two pure systems~\eqref{eq:em-scalar-systems}, we propagate the entire real joint covariance without fixing a coordinate gauge, imposing a wavelength scale, or bounding second derivatives.

\begin{theorem}[Scale-free propagation for Einstein--Maxwell and free scalar]
\label{thm:scale-free}
On a common time-oriented open four-manifold in a fixed smooth atlas, let smooth solutions $(g_i, Y_i)$ of either line of Eq.~\eqref{eq:em-scalar-systems} ($Y_i = F_i$ or $d\phi_i$) converge to a smooth Lorentzian metric $g$ and smooth field $Y$ such that on every compact subset,
\begin{equation}
\begin{aligned}
  g_i &\longrightarrow g \text{ uniformly}, \\
  Y_i &\longrightarrow Y \text{ in distributions}, \\
  \sup_i &\bigl(\|\partial g_i\|_{L^p} + \|Y_i\|_{L^p}\bigr) < \infty,
  \quad p > 3.
\end{aligned}
\label{eq:scale-free-reg}
\end{equation}
Then $Y$ solves its source-free resolved field equation ($dF = 0$, $\nabla^a F_{ab} = 0$ or $\Box_g\phi = 0$). Along a subsequence there exists a positive real symmetric matrix-valued Radon measure $\mathcal{M}$ on future null directions---the physical joint gradient covariance---satisfying Eq.~\eqref{eq:hamiltonian-transport} with the Maxwell generator of Eq.~\eqref{eq:general-generator} ($f = 1, b = 0, d = 0$) or $K = 0$ for the scalar. Its diagonal blocks yield the gravitational and material variances separately, its base projections have local $L^{p/2}$ densities for finite $p$, and directional atoms are permitted.
\end{theorem}

\emph{Decisive proof idea.}---Full details appear in Supplemental Material, Appendix~A, Sec.~3. Without a wavelength ansatz, two short waves---possibly in different field equations---can beat at the wavelength of a longer wave, while a scalar variational trace controls only the summed energy. First, on a small ball extract local primitives $Y_i - Y = dz_i$ with $z_i \to 0$ in $L^p$ and $\partial z_i$ bounded in $L^p$ (via $\delta\Delta_H^{-1}$ plus a radial correction for Maxwell, or mean-zero primitives for the scalar), casting $u_i = (g_i - g, z_i)$ into a single coupled system $E(\mathcal{U}) = c^{ab}\partial_{ab}\mathcal{U} - \mathcal{G}\partial C(\mathcal{U}, \partial\mathcal{U}) + B_g(\partial\mathcal{U}, \partial\mathcal{U})$ ($c = g^{-1}$) with frozen constant-metric symbol $P_b(\xi) = -q_b(\xi)1 + \mathcal{G}(\xi)C_b(\xi)$ satisfying $P_b(1 - R) = 0$ and $R P_b = -q_b R$, where $R(\xi)$ projects orthogonally off pure metric and potential gauges. Divergence testing yields $P_g M_* = 0$ for the microlocal defect measure $M_*$ of $|D_x|u_i$; projecting onto the physical quotient gives $\mathcal{M}$, and varying the first-derivative Einstein density~\cite[Lemmas~2--3, Prop.~5]{VacuumTransport2026} yields the stress law in Eq.~\eqref{eq:hamiltonian-transport}.

Second, to transport the full real matrix including cross blocks, test Eq.~\eqref{eq:em-scalar-systems} against skew pseudodifferential matrices $\mathcal{A}$ of principal symbol $i a(x,\xi)$ sandwiched between $R(D)$ projections so $(\mathcal{G}\partial)^*\mathcal{A} = 0$ identically. Commutator bounds~\cite[Prop.~10]{VacuumTransport2026} reduce remainders beyond quadratic order to $o(1)$, leaving a linear transport pairing plus a cubic integral. Partitioning into balls of radius $r \downarrow 0$ and excising cells above energy threshold $D_0 \to \infty$~\cite[Sec.~3]{VacuumTransport2026} reduces cubic vanishing to compactly supported waves $w$ on a frozen metric $b$ satisfying $P_b(\widehat{D})(|D|w) \to 0$ in $L^3$ and $\partial_a(c_i^{ab}\partial_b R(D)w) = f_i^{(1)} + f_i^{(2)}$, where the spacetime coefficient matrix $c_i^{ab}$ acts identically as a scalar matrix on every metric and matter component.

Third, splitting Fourier space into comparable frequencies and three separated high--high--low sectors (gap $K \ge 8$) uses the componentwise trilinear multiplier bounds of~\cite[Lemmas~17--18, 20; Prop.~23]{VacuumTransport2026}; skewness cancels the zero-ratio pole, yielding a limiting distribution $T$ annihilating $P_b(e)U_1$, $P_b(n)U_2$, and $P_b(n)U_3$. Fourth---the decisive cross-sector step---testing the dyadic band equation for $v_k = d_k R(D)w$ against $V_k = m_k\mathcal{A}_r v_k$ (with truncated low-frequency factor $m_k$ and matrix symbol $r_1(-n)^t = -r_1(n)$) exploits the scalar nature of $c_i^{ab}$ to allow both odd symmetric and even antisymmetric matrix parities; band-commutator and vector-convolution bounds~\cite[Lemmas~8--9, 27; Prop.~28]{VacuumTransport2026} for $p > 3$ (using finite $L^{p/(p-3)}$ control of $\sup_k |m_k|$) yield the mixed long--short identity $T[b^{-1}(e,n)\mathcal{B}(e,n)(U_1, R(n)U_2, R(n)U_3)] = 0$. Fifth, diffeomorphism covariance eliminates all gauge slots and smooth division removes non-collinear null triples; on a collinear null line, freezing to a plane wave $-2\,dv\,dw + G_{ij}(v)\,dy^i dy^j$ with $v$-dependent transverse matter annihilates the symmetrized cubic symbol on $\ker P_b(\ell)$, while cap-sum interpolation~\cite[Prop.~19]{VacuumTransport2026} on caps of aperture $\delta \downarrow 0$ gains $\delta^{1 - 3/(Q-2)}$ ($Q > 5$) across the collar. Evaluating the surviving linear pairing on an optical graph $k = dv$ descends modulo gauge to $\nabla_{H_q} - 2K$.

Conversely, every measurable positive real covariance mark on a regular incident total flux is realized locally on one common spacetime region by exact solutions of Eq.~\eqref{eq:em-scalar-systems}.

\begin{theorem}[Same-region local realizability for Einstein--Maxwell and free scalar]
\label{thm:local-recovery}
Take a smooth solution of the resolved field equation and Eq.~\eqref{eq:hamiltonian-transport} near a spacelike slice through a point. Labeling initial covariant spatial directions by unit coordinate covectors $\omega \in S^2$, assume the incident total flux has the form
\begin{equation}
  I_0(dx, d\omega) = i_0(x, \omega)\,d^3x\,d\sigma(\omega),
\label{eq:incident-flux}
\end{equation}
with $\sigma$ a finite positive direction measure on $S^2$ and $i_0 \ge 0$ jointly continuous with all spatial derivatives on a closed ball times $\operatorname{supp}\sigma$ (admitting smooth angular densities and fixed-direction atoms). Prescribe any measurable positive unit-trace real covariance mark relative to $I_0$, propagated by Eq.~\eqref{eq:hamiltonian-transport}.

Then on one relatively compact two-sided neighborhood of the point there exists a sequence of smooth exact solutions of Eq.~\eqref{eq:em-scalar-systems} whose metrics and local potentials (or scalars) converge uniformly in one chart, whose first derivatives converge weakly in every finite local $L^r$ ($1 \le r < \infty$), and whose incoming and spacetime real covariances converge on smooth directional quadratic tests to the prescribed covariance and its transport; on the initial ball, induced metrics converge uniformly and spatial gradients and second fundamental forms converge weakly in every finite $L^r$. For a fixed finite smooth optical background with distinct directions and one smooth real joint column each, nonresonant frequency ratios held fixed as $\lambda \downarrow 0$ yield pointwise bounds $|\partial^k(\mathcal{U}_\lambda - \mathcal{U})| \le C_k\lambda^{1-k}$ through any preassigned finite order.
\end{theorem}

Prescribing only scalar energy shares or the four Maxwell observables of Proposition~\ref{prop:em-four} suffices via a measurable positive lift (block-diagonal for the scalar; Gram lift for Maxwell; nonunique because distinct gravitational polarizations share the same energies). Zero resolved field still permits positive material wave energy, while a purely gravitational target with zero resolved matter remains vacuum. By comparison, vacuum realization on a prescribed closed-slice slab for smooth annular preparations---with an auxiliary source buffered away from the physical region and leading gravitational field---is proved by OpenAI~\cite[Theorems~A, 32.1, 32.4, 37.1; Assumption~32.2]{OpenAI2026III}, whereas in Eq.~\eqref{eq:em-scalar-systems} both physical fields propagate directly through the wave region. The same background estimates yield local uniqueness of the regular resolved evolution from constrained geometry, resolved matter data, and total flux~\eqref{eq:incident-flux}.

\emph{Decisive construction idea.}---Full estimates appear in Supplemental Material, Appendix~B, Secs.~1--4, extending Wen~\cite[Eqs.~(2)--(53)]{Wen2026Vacuum} to coupled fields. First, the resolved data and unsplit total flux~\eqref{eq:incident-flux} fix one common neighborhood before covariance factorization via conformal constraint inversion, normal curl evolutions for $(F, *_b F)$ that remain symmetric hyperbolic off the constraint surface, and screen-shear bounds~\cite[Eqs.~(7)--(8)]{Wen2026Vacuum}. Second, we approximate the measurable mark in $L^1(I_0)$ by smooth trace-one sections, discretize $\sigma$ by positive quadratures, and factor nodal covariances into real columns: distinct columns are nudged onto slightly separated directions while metric and potential entries inside each column keep the \emph{same phase} so cross blocks survive averaging. Third, using separated scales $v_A = R_0^A u_A$ at fixed resolution, we build trigonometric formal profiles through order $\lambda^3$ (extending Touati~\cite[Theorem~1.3]{Touati2024} and Wen~\cite[Eqs.~(13)--(20)]{Wen2026Vacuum}) solving the same projected transport in both sectors at orders zero and one. Fourth, after correcting oscillating electric divergence, the scaled conformal inverse~\cite[Eqs.~(25)--(26)]{Wen2026Vacuum} solves the stream-free constraints with $O_N(\lambda^2)$ corrections while preserving both Gauss constraints. Fifth, co-moving refracted phases $\theta_A = v_A/\lambda + \lambda\psi_A$ shifted identically in the metric, potential, and harmonic/Lorenz gauge sources cancel the singular $O(\lambda^{-1})$ refraction term simultaneously in both sectors. Once uniform energy bounds close on the fixed interval for small $\lambda$, exactness follows hierarchically: the Maxwell gauge discrepancy obeys a homogeneous wave equation first, after which exact Maxwell stress conservation makes the Einstein harmonic discrepancy obey a homogeneous wave equation by contracted Bianchi.

\subsection{General four-dimensional single-scale propagation}
\label{subsec:single-scale}

Allowing arbitrary scalar target geometries and parity-even and parity-odd gauge couplings~\eqref{eq:general-action} in four dimensions without symmetry or a finite-phase ansatz, the full real joint covariance still obeys Eq.~\eqref{eq:hamiltonian-transport} under bounded single-scale profiles.

\begin{theorem}[General four-dimensional single-scale propagation]
\label{thm:single-scale}
On a common open four-manifold in fixed smooth charts, let $Y_\epsilon = (g_\epsilon, A_\epsilon, \phi_\epsilon)$ be smooth exact solutions of the Euler--Lagrange equations of Eq.~\eqref{eq:general-action} converging to a smooth limit $Y = (g, A, \phi)$ with $g$ Lorentzian. Using local potential representatives and scalar charts without imposing harmonic or Lorenz gauge, assume on every compact subset that $u_\epsilon = Y_\epsilon - Y$ satisfies as $\epsilon \downarrow 0$
\begin{equation}
  |u_\epsilon| \le C\epsilon, \quad
  |\partial u_\epsilon| \le C, \quad
  |\partial^2 u_\epsilon| \le C/\epsilon.
\label{eq:single-scale-bounds}
\end{equation}
Then the resolved fields satisfy the Euler--Lagrange equations of Eq.~\eqref{eq:general-action}, and along a subsequence there exists a positive real symmetric matrix measure $\mathcal{M}$ on future null directions (independent of chart and local potential representative) obeying Eq.~\eqref{eq:hamiltonian-transport} with the full conversion generator~\eqref{eq:general-generator}. Moreover, the second line of Eq.~\eqref{eq:hamiltonian-transport} holds on the frequency-resolved spectral measure for smooth tests supported in any compact frequency band away from zero.
\end{theorem}

\emph{Decisive proof idea.}---Full details appear in Supplemental Material, Appendix~C, Sec.~7. Rescaling to $w_{\epsilon,x}(y) = u_\epsilon(x + \epsilon y)/\epsilon$ yields uniformly bounded $C^{1,1}$ norms and hence weak conditional profile laws $\mathbb{P}_x(dw)$ stationary under $y$-translations for almost every $x$, solving $\mathcal{P}_x(D_y)w = 0$ with finite fourth spectral moment $\int (1 + |k|^4)\tr\,dM_x(k) \le C$. Testing with a band-limited real skew probe $\mathcal{A}_\epsilon$ of symbol $i a(x, k)/\epsilon$ sandwiched between $R(\epsilon D)$ projections leaves a linear transport pairing plus a stationary cubic expectation. First, the translation-invariant atom $w_0$ at $k = 0$ enters only through the scalar-in-components self-adjoint operator $c'_g[(w_0)_g]^{ab}\partial_{ab}$ and cancels by skewness even when correlated with the waves. Second, smooth band passes excise zero and infinite frequencies in $L^2(\mathbb{P}_x)$. Third, gauge inputs drop by linearized diffeomorphism covariance of Eq.~\eqref{eq:general-action}, while stationary triple expectations vanish unless three null frequencies sum to zero, forcing collinearity on one signed null line where the Rosen plane-wave calculation shows the output is purely longitudinal and killed by the probe. Fourth, partitioning a fixed annulus into caps of aperture $\eta \downarrow 0$ with rescaled-box $L^1$ Fourier bounds controls all singular angular correlations at cost $O(\eta)$, after which removing band cutoffs completes Eq.~\eqref{eq:hamiltonian-transport}.

\subsection{Exact two-characteristic crossing waves at finite edge energy}
\label{subsec:crossing}

Restricting to two crossing families in the symmetry class~\eqref{eq:crossing-metric} drops the single-scale derivative bounds~\eqref{eq:single-scale-bounds} completely: bounded incident $L^2$ edge energy alone controls both forward propagation and full realizability for every coupling in Eq.~\eqref{eq:general-action}. Define the area-weighted null derivatives
\begin{equation}
\begin{aligned}
  W_j &= (z_j, m_j, s_j) \\
  &= \left(\sqrt{\tfrac{r}{2}}[E^t M_j E],\; \sqrt{2}\,S A_j E,\;
          \sqrt{2r}\,\phi_j\right)
\end{aligned}
\label{eq:area-weighted}
\end{equation}
for $j = u, v$, where $E^t M E = 1$ is an oriented screen frame parallel-transported along rays and $[D] = D_{11} + i D_{12}$. In these variables the Einstein constraints are $l_u = |W_u|^2/(2\alpha) - \alpha/(4r)$ and $l_v = |W_v|^2/(2\beta) - \beta/(4r)$, while the full coupled wave equations reduce to the closed first-order transport pair (Supplemental Material, Appendix~C, Sec.~2.2)
\begin{equation}
\begin{aligned}
  D_v W_u &= \mathcal{K}_v W_u - \frac{\alpha}{2r} Q W_v, \\
  D_u W_v &= \mathcal{K}_u W_v - \frac{\beta}{2r} Q W_u,
\end{aligned}
\label{eq:crossing-transport}
\end{equation}
where $Q$ projects onto $(z, s)$ and $\mathcal{K}_u$ reverses the sign of the parity-odd coupling $b$ relative to $\mathcal{K}_v$ because the null-coordinate order exchanges.

\begin{theorem}[Crossing-wave propagation and realizability at finite edge energy]
\label{thm:crossing}
Fix a regular characteristic rectangle $[0, U] \times [0, V]$ with $r = r_0 + \alpha u + \beta v \ge r_* > 0$ ($\alpha\beta \neq 0$) in Eq.~\eqref{eq:crossing-metric} for any coupling $(h, f, b)$ of Eq.~\eqref{eq:general-action}.
\begin{enumerate}
  \item \emph{Forward propagation.} Let smooth exact solutions $(M_i, \phi_i, A_i, l_i)$ have a common corner limit, convergent corner $l_i(0,0)$, and uniformly bounded incident edge energy
  \begin{equation}
    \sup_i \!\left(\int_0^U |W_{u,i}(u, 0)|^2\,du
           + \int_0^V |W_{v,i}(0, v)|^2\,dv\right) < \infty.
  \label{eq:edge-energy}
  \end{equation}
  Along a subsequence with uniform edge limits, the resolved fields $X = (M, \phi, A)$ are uniquely determined by their edge limits and the derivative defects satisfy
  \begin{equation}
  \begin{aligned}
    W_{u,i}(u, v) - W_u(u, v)
    &= T(u, v)\bigl(W_{u,i}(u, 0) - W_u(u, 0)\bigr) \\
    &\quad + o_{L^2_u L^\infty_v}(1),
  \end{aligned}
  \label{eq:strong-linewise}
  \end{equation}
  where $T(u, v)$ is the continuous orthogonal propagator of $\mathcal{K}_v$ (and analogously for $W_v$). Hence $d\Sigma_u(u; v) = T(u, v)\,d\Sigma_u^0(u)\,T(u, v)^t$ on every transverse slice, with conserved traces $dI_u, dI_v$, and
  \begin{equation}
    l(u, v) = l_X(u, v) + \frac{I_u([0, u])}{2\alpha}
              + \frac{I_v([0, v])}{2\beta},
  \label{eq:crossing-l}
  \end{equation}
  where $l_X$ solves the constraints for $X$. For atomless $I_u, I_v$ (including singular continuous measures), $l_i \to l$ uniformly and the calibrated affine readings~\eqref{eq:calibrated-readings} converge on every fixed continuous gate; an interior atom of mass $m_*$ in $I_u$ creates a jump $m_*/(2\alpha)$ in $l$ while linewise covariance transport survives.
  \item \emph{Full realizability.} Conversely, any compatible finite-energy (or smooth) resolved edge maps and two finite positive real matrix measures on $[0, U], [0, V]$ with atomless traces are realized on the entire rectangle by smooth exact solutions of Eq.~\eqref{eq:general-action}. Smooth resolved edges and fixed smooth columns also satisfy Eq.~\eqref{eq:single-scale-bounds} on the interior, supplying exact witnesses for Theorem~\ref{thm:dichotomy} in both regimes.
\end{enumerate}
\end{theorem}

\emph{Decisive proof idea.}---Full derivations appear in Supplemental Material, Appendix~C, Secs.~3--4. By Eq.~\eqref{eq:crossing-transport} and skewness of $\mathcal{K}$, $\partial_v|W_u|^2 = -\alpha\langle Q W_u, Q W_v\rangle/r$ and its $u$-partner; iterating the resulting integral inequalities gives $|W_{u,i}(u, v)| \le |W_{u,i}(u, 0)| + C_*$ and $|W_{v,i}(u, v)| \le |W_{v,i}(0, v)| + C_*$ uniformly, confining $(M_i, \phi_i)$ to a compact target set and bounding $\partial_{uv} X_i$ in $L^2(du\,dv)$. Every mixed product pairs one $u$-derivative with one $v$-derivative, so integration by parts determines the unique resolved map $X$. Along each ray, integrating $K_i - K$ against $X_i - X$ by parts yields $\sup_{u,v}|\int_0^v (K_i - K, H_i - H)\,dt| \le C\|X_i - X\|_\infty$, and Gronwall on the fundamental matrix proves Eq.~\eqref{eq:strong-linewise} with no comparison of edge wavelengths; in particular, a two-scale scalar edge combining cosines of wavelengths $\epsilon$ and $\epsilon^2$ satisfies Eq.~\eqref{eq:edge-energy} while violating Eq.~\eqref{eq:single-scale-bounds}. For realizability, smooth column factorizations $\Sigma^0 = \sum_j c_j c_j^t\,du$ are prescribed via $\delta X_\epsilon(u) = B(X, r)^{-1}\sum_j (\sqrt{2}\epsilon/j) c_j(u)\sin(ju/\epsilon)$ (common harmonics inside each column, distinct harmonics across columns), giving $O(\epsilon)$ interior displacement and $O(\epsilon^{-1})$ second derivatives; mollification and smooth square roots reach arbitrary atomless-trace matrix measures.

\section{Two mechanism controls: minimal charge and fixed positive rest mass}
\label{sec:controls}

Two physically natural matter models test the boundaries of the conversion mechanism in Eq.~\eqref{eq:general-generator}: a minimally coupled charged scalar field, which shares the light cone and sources Maxwell's equations with an electric current, and collisionless Vlasov particles of a single fixed positive rest mass, whose high-momentum tail can escape onto the null cone. Neither model opens a transverse conversion channel with gravitational waves.

\subsection{Minimally coupled charge and the 1977 Choquet-Bruhat--Taub system}
\label{subsec:charge}

Couple four-dimensional Einstein--Maxwell gravity to a complex scalar $\Phi$ of fixed finite charge $e$ and mass $\mu$ via $D_a\Phi = (\nabla_a + i e A_a)\Phi$ and action density $R - F : F - 2|D\Phi|^2 - 2\mu^2|\Phi|^2$, giving $\nabla_a F^{ab} = e\ImPart(\bar{\Phi} D^b\Phi)$, $D_a D^a\Phi = \mu^2\Phi$, and $\operatorname{Ric}_{ab} = 2(F_{ac} F_b{}^c - \tfrac{1}{4}g_{ab} F:F) + 2\RePart(\overline{D_a\Phi} D_b\Phi) + \mu^2|\Phi|^2 g_{ab}$.

\begin{proposition}[Minimal charge control and sharp five-observable count]
\label{prop:charged-control}
For smooth exact solutions of this charged system at fixed finite $e, \mu$ satisfying the four-dimensional single-scale bounds~\eqref{eq:single-scale-bounds} with smooth resolved limit, the physical amplitudes $(z, m, \psi)$ (with $\psi$ complex in the charge plane) obey Eq.~\eqref{eq:hamiltonian-transport} with the decoupled scalar generator
\begin{equation}
  z' = -P m, \qquad m' = \bar{P} z, \qquad \psi' = -i e A(L)\psi.
\label{eq:charged-transport}
\end{equation}
Because the gauge-dependent phase rotation leaves $|\psi|^2$ invariant, the sharp universal minimum for gravitational and total wave energy is five real observables: the four entries of the $2 \times 2$ Hermitian Maxwell--gravity block plus one scalar energy. This lower bound is realized at any fixed $(e, \mu)$ by exact crossing-wave solutions obeying Eq.~\eqref{eq:single-scale-bounds}.
\end{proposition}

\emph{Mechanism and Choquet-Bruhat--Taub (1977) attribution.}---Full derivations appear in Supplemental Material, Appendix~C, Sec.~10. Relative to neutral fields, the charge and mass terms are smooth and at most linear in first derivatives, leaving the frozen principal operator, derivative Hessian, and mean quadratic stress unchanged with $O(\epsilon)$ Taylor remainders. In the linear transport coefficients, the fast electric current $e k^b\ImPart(\bar{\Phi}\psi)$ is longitudinal and drops out on the screen; the fast scalar stress carries a $k$ leg; and the fast potential divergence and metric connection in $D_a D^a\Phi$ vanish on the physical kernel, leaving only $-i e A(L)\psi$. For the sharp lower bound at fixed $(e, \mu)$, restrict Eq.~\eqref{eq:crossing-metric} to variable $r(u, v)$, real $\Phi = \phi(u, v)$, and transverse $A$: this consistent reduction gives $r_{uv} = e^{2l} r V \phi^2$ with $V = \mu^2 + e^2 |AE|^2/r$, perturbing the neutral zero-resolved-scalar construction of Theorem~\ref{thm:crossing} ($\|\phi\|_\infty = O(\epsilon)$) at residual $O(\epsilon)$ on the same rectangle with identical limiting covariances.

The periodic high-frequency analysis of Choquet-Bruhat and Taub~\cite[Eqs.~(3.11), (4.4), and~(5.8), pp.~568--570]{ChoquetBruhatTaub1977} already exhibits the signed opposite tensor--photon exchange terms $\nabla\cdot(l B^2) = -X$ and $\nabla\cdot(l M) = k_{\rm CT} X$ ($X = p_\rho H^\rho{}_\alpha B^\alpha$) alongside separate scalar-norm conservation $\nabla\cdot(l|s|^2) = 0$. On p.~568 of~\cite{ChoquetBruhatTaub1977}, the metric-coupling term $-p_\rho H^\rho{}_\alpha$ present in Eq.~(3.9) is missing from displayed Eq.~(3.10) though retained in contracted Eq.~(3.11); restoring it and projecting onto the screen yields $2\nabla_l B + (\nabla\cdot l)B = -H p$, reproducing Eq.~\eqref{eq:charged-transport} after normalization ($k_{\rm CT} = 2$). Moreover, their p.~571 remark on generating gravitational perturbations from a rapid scalar via the electromagnetic field concerns the unprojected system with a longitudinal current: with zero incident transverse tensor and photon amplitudes, uniqueness of the homogeneous pair in Eq.~\eqref{eq:charged-transport} keeps both identically zero, in contrast to $\Lambda(s)P$ in Eq.~\eqref{eq:general-generator}.

\subsection{Fixed positive rest mass and the escaped null boundary}
\label{subsec:fixed-mass}

What changes when massless fields are replaced by collisionless particles of a single fixed positive rest mass $m_0 > 0$? Consider smooth exact solutions of the massive Einstein--Vlasov system $G_{ab} = 8\pi T_{ab}$ with nonnegative distribution functions $f_i \ge 0$ on the future mass-$m_0$ shell $q_{g_i}(p) + m_0^2 = 0$, $p^0 = (g_i^{-1}p)^0 > 0$. Using spatial covariant momentum $\mathbf{p}$, homogenize momentum and mass together via $(z, \eta) = (p, m_0)/|(p, m_0)|_{\rm Eucl} \in S^4$ with $\eta \ge 0$, and define on degree-two tests the compactified particle energy measure
\begin{equation}
  \mathcal{F}_i[\beta]
  = 8\pi \int \beta(x, p, m_0)\,f_i(x, \mathbf{p})\,\frac{dx\,d^3\mathbf{p}}{p^0},
\label{eq:vlasov-measure}
\end{equation}
absorbing the squared Euclidean length $|(p, m_0)|_{\rm Eucl}^2$ into the measure on the closed hemisphere $\eta \ge 0$. Let $\rho_i$ denote the total fiber mass of $\mathcal{F}_i$ per coordinate spacetime volume, locally comparable to normal observer energy.

\begin{theorem}[Three decoupled populations at fixed positive mass]
\label{thm:fixed-mass}
On a common time-oriented open four-manifold in a fixed smooth atlas, let smooth exact massive Einstein--Vlasov solutions at a single fixed mass $m_0 > 0$ satisfy $g_i \to g$ locally uniformly to a smooth Lorentzian metric $g$ and, on every compact subset,
\begin{equation}
\begin{gathered}
  \sup_i \!\left(\|\partial g_i\|_{L^p} + \|\rho_i\|_{L^s}\right) < \infty, \\
  p > 3, \qquad s > 1, \qquad \frac{1}{p} + \frac{1}{s} < 1.
\end{gathered}
\label{eq:vlasov-reg}
\end{equation}
Along a subsequence there exist a weak compactified particle energy measure $\mathcal{F}$ on $\eta \ge 0$ and a gravitational covariance $\mathcal{M}_g$ on future null directions with trace $\mu_g$ such that
\begin{equation}
\begin{aligned}
  G_{ab}(g)\,j\,dx &= \int z_a z_b\,d\mathcal{F} + \int k_a k_b\,d\mu_g, \\
  \mathcal{F}\!\left[\{q_g, a\}_{x,p}\right] &= 0, \qquad
  \mu_g[H_q a_0] = 0,
\end{aligned}
\label{eq:vlasov-limit}
\end{equation}
where $a$ is degree one in $(p, m)$ (bracket at fixed $m$) and $a_0$ is degree one in $p$. Moreover, $\mathcal{M}_g$ obeys the gravitational block of Eq.~\eqref{eq:hamiltonian-transport} with $K = 0$, the interior ($\eta > 0$, $p = m_0 z/\eta$) and escaped null-boundary ($\eta = 0$) populations obey separate transport laws, the particle stress trace is $-\int \eta^2\,d\mathcal{F}$, uniform tightness at high momentum removes the $\eta = 0$ component, and neither particle population exchanges energy with gravitational waves.
\end{theorem}

\begin{theorem}[Local three-population realizability at a single fixed mass]
\label{thm:fixed-mass-converse}
Take a smooth limiting solution of Eq.~\eqref{eq:vlasov-limit} carrying a smooth interior distribution $f_{\rm int}$ with locally compact momentum support, a smooth incident angular energy at $\eta = 0$, and either a smooth gravitational angular intensity or finitely many smooth gravitational streams as in Theorem~\ref{thm:local-recovery}. Locally about each interior point, smooth exact Einstein--Vlasov solutions at the single fixed mass $m_0 > 0$ achieve finite-moment metric convergence as in Theorem~\ref{thm:local-recovery}, weak particle-energy convergence on $\eta \ge 0$, local $L^2$ distribution convergence on bounded momenta, and locally uniformly bounded observer energies.
\end{theorem}

\emph{Decisive proof ideas.}---Full derivations appear in Supplemental Material, Appendix~A, Sec.~6 and Appendix~B, Sec.~5. In Theorem~\ref{thm:fixed-mass}, taking $s_* = \min(s, p/2) > p'$ lets the pure metric cubic cancellation of Theorem~\ref{thm:scale-free} run with an extra $L^{s_*}$ forcing. For the mixed wave--particle force pairing $\int v^a v^b[\operatorname{Op}_x(a)(|D|h_i)_{ab}]\,d\mathcal{F}_i$ ($v = z^{\sharp_g}$) and reciprocal particle-stress pairing near the collinear null face $\eta = 0$, $z = \pm e$, the shell identity $q_g(z) + \eta^2 = 0$, streaming $e(v) = 0$, and the linearized Ricci constraint force a \emph{quadratic} angular vanishing $U(v, v) \equiv U(d^\sharp, d^\sharp) + (q(d) + \eta^2)(2\epsilon U(Y_0, v) - \tr_g U)$ ($d = z - \epsilon e$, $e(Y_0) = 1$), matched by $T^{ab} z_a z_b = T^{ab}(z - \epsilon e)_a(z - \epsilon e)_b$ from transversality and trace-freeness of the dual probe $T^{ab}$. Wave-cap expansion on $S^3$ with $s_0 = \min(s, 2)$ and $r = s_0' < p$ via~\cite[Prop.~19]{VacuumTransport2026} gains $\delta^{2 - 3(r - 2)/(r(Q - 2))}$ across $|z - \epsilon e|^2 + \eta^2 \le 4\delta^2$ and annihilates both pairings; in Einstein--Maxwell, the resolved screen vector $P$ breaks this quadratic suppression.

In Theorem~\ref{thm:fixed-mass-converse}, adding a scaled species $R^{-4} F_\infty(x, \mathbf{p}/R)$ ($R \to \infty$, effective mass $m_0/R$, unit stress scaling) first approximates the $\eta = 0$ population by a single compact-support massive density $f_0$ per stage. Turning on gravitational waves with frequencies separated on the compact momentum buffer makes $r_A = X_b v_A \neq 0$ because $(1, V_b)$ is timelike, inverting formal kinetic residuals. To eliminate the $\lambda^{-1/2}$ sup-norm derivative loss in $\lambda^2\partial_x^2 w$, we adapt the elliptic nonresonant-smoothing splitting of Bouchut, Golse, and Pallard~\cite[Sec.~2, Lemma~1]{BouchutGolsePallard2004} in spatial parameter-dependent form, writing $\partial_j w = X_b U_j + \mathcal{R}_j$ via the positive-definite spatial operator orthogonal to $T = \partial_t + V_b\cdot\partial_x$, and absorbing the singular force increment into $\Pi_j = p_j + \lambda B_j^\psi - \lambda^2 a : U_j$ ($a = -\partial_g \mathcal{H}_b$). Bounded rescaled velocity derivatives in $(x, \Pi)$ close the six-dimensional Gronwall bootstrap on the fixed interval.

\section{Directional information, angular moments, and ray-averaged recovery}
\label{sec:directional}

The minimal counts of Theorem~\ref{thm:dichotomy} apply \emph{per incident position and direction}. Two complementary questions govern spatially or angularly resolved measurements: first, whether angle-integrated sector energies can be predicted from finitely many initial angular moments, and second, when ray-averaged microscopic curvature detects the material energy share directly.

\begin{proposition}[Angular obstructions]
\label{prop:angular-obstructions}
\begin{enumerate}
  \item \emph{Geometry separation from equal initial stresses.} In the eight-beam initial data of Sec.~\ref{sec:intro} (for either Einstein--Maxwell or Einstein--massless scalar with constant scalar value and normal derivative), keep a fixed strictly interior sector fraction on every beam and replace $E_*/8$ by $d_\epsilon^{(\pm)}(x) = \frac{E_*}{8}(1 \pm a\,\epsilon_1\epsilon_2\epsilon_3\sin x^1)$ ($0 < a < 1$). Both preparations share identical initial sector stresses everywhere on the initial ball and identical beam weights at the origin, yet their exact realizations under Theorem~\ref{thm:local-recovery} develop distinct limiting geometries:
  \begin{equation}
  \begin{aligned}
    \Delta(\nabla_\nu \operatorname{Ric})_{23}(0)
    &= -\sum_\epsilon \omega_1\omega_2\omega_3\,\Delta\partial_1 d_\epsilon(0) \\
    &= -\frac{2a E_*}{3\sqrt{3}}.
  \end{aligned}
  \label{eq:ricci-jump}
  \end{equation}
  \item \emph{Fixed-geometry failure of arbitrary finite angular moments and linear masks.} Fix any integer $L_0 \ge 0$, set $D = L_0 + 5$, and choose $N > 2D$ equally spaced equatorial directions $n_j = (\cos t_j, \sin t_j, 0)$, $t_j = 2\pi j/N$. On the spatially flat radiation universe $g = a(t)^2(-dt^2 + d\mathbf{x}^2)$ with $a(t) = 1 + ct$ ($c > 0$, initial total Ricci energy $E_0 = 3c^2$), assign total weight $2/3$ equally across the ring and $1/6$ to each normal pole. In the Einstein--free real scalar model with zero resolved scalar, prescribe gravitational fractions $p_j^\pm(\mathbf{x}) = \tfrac{1}{2} \pm \eta w(\mathbf{x})\cos(D t_j)$ ($0 < \eta < \tfrac{1}{2}$, $w(\mathbf{x}) = (x_1/R)^D$ locally) on the ring and $1/2$ on the poles, with one real joint column per ray. Both preparations share the exact same total directional energy everywhere---hence the same limiting spacetime---and identical pointwise initial angular moments through order $L_0$ of the full limiting frequency-integrated matrix. Yet at small conformal time $t > 0$, the angle-integrated gravitational energy at the origin differs by
  \begin{equation}
    \Delta G(t, 0) = 2\eta (3c^2) a(t)^{-4}\,\frac{2}{3}
                     \left(\frac{-t}{R}\right)^D 2^{-D} \neq 0,
  \label{eq:flrw-jump}
  \end{equation}
  persisting on a volume gate and realized by exact solutions via the finite-stream clause of Theorem~\ref{thm:local-recovery}. Allowing unbounded beam counts, a ring construction likewise annihilates any prescribed finite list of position-independent linear angular masks while giving a nonzero signal at arbitrarily small positive time.
\end{enumerate}
\end{proposition}

\emph{Mechanism.}---Full derivations appear in Supplemental Material, Appendix~A, Sec.~4 and Appendix~C, Sec.~11. In part~(1), $\sum_\epsilon \epsilon_1\epsilon_2\epsilon_3\omega_{i_1}\cdots\omega_{i_m} = 0$ for all $m \le 2$, hiding the perturbation from initial stresses while the third moment enters streaming. In part~(2), the isotropic second moment sources the exact radiation geometry independently of the gravity--scalar split; using one joint column makes the cross product $\sqrt{p(1-p)}$ identical for both signs, and the tensor projector contributes at most four azimuthal harmonics, so harmonics up to $L_0 + 4 < D$ average to zero with $N > 2D$ preventing aliasing. At $t > 0$, rays reaching the origin sample emission points $-t n_j$, where $\cos(D t_j)\cos^D t_j$ averages to $2^{-D}$. For arbitrary finite lists of position-independent linear masks, taking more ring directions than real constraints produces a nonzero null vector $b_j$, and the Vandermonde determinant supplies $m < N$ with $\sum_j b_j(d\cdot n_j)^m \neq 0$ for a generic spatial axis $d$.

Because the limiting metric Ricci tensor in Eq.~\eqref{eq:hamiltonian-transport} sees only the summed energy $dI$, measuring the material share alone in the scale-free preparations of Theorem~\ref{thm:local-recovery} requires probing the microscopic null Ricci curvature $\operatorname{Ric}(g_i)(V_i, V_i) = \mathcal{T}(g_i, Y_i)(V_i, V_i)$ along matched null geodesics.

\begin{proposition}[Conditional ray-averaged recovery at separated scales]
\label{prop:ray-average}
For preparations in Theorem~\ref{thm:local-recovery} with smooth incident matrix densities in Eq.~\eqref{eq:incident-flux}, choose at each finite approximation stage first an angular discard aperture $\delta \downarrow 0$, then frequency scale ratios $c_B/c_A$ large enough to prevent pairwise phase cancellation outside that aperture, and finally wavelengths $\lambda_i \downarrow 0$. Let $x_i(s)$ and $x(s)$ be matched affinely parametrized null geodesics of $g_i$ and $g$ with tangents $V_i$ and $V$ (matching initial spatial covectors through their respective future null roots). On any compact normalized family of geodesic segments with a margin inside the chart, and for any fixed $0 < \alpha < 1$ with averaging length $\ell_i = \lambda_i^\alpha$, one has uniformly
\begin{equation}
\begin{gathered}
  (x_i, V_i) \longrightarrow (x, V), \\
  \frac{1}{\ell_i}\int_s^{s+\ell_i} \operatorname{Ric}(g_i)(V_i, V_i)\,dr \\
  \longrightarrow \mathcal{T}(V, V) + \int k(V)^2\,d\rho_{\rm mat}(x, k),
\end{gathered}
\label{eq:ray-average}
\end{equation}
where $\rho_{\rm mat}$ is the material energy measure per spacetime volume at the optical graph representatives.
\end{proposition}

Applied just after the initial slice of Sec.~\ref{sec:intro}, a probe ray not parallel to the sign-flipped beam reads different microscopic null Ricci averages despite the identical limiting metric $g$ (compare vacuum beam-shear focusing in~\cite[Eq.~(37.5)]{OpenAI2026III}). The proof (Supplemental Material, Appendix~A, Sec.~5) combines the uniform derivative expansion of Theorem~\ref{thm:local-recovery} with nonstationary-phase integration by parts along $x_i(s)$: near-collinear beams ($|\kappa_A(V_i)| \le 2\delta$) cost $O_N(\sqrt{\delta})$ uniformly in the ratios, while imposing $c_B\delta > 2c_A\sup|\kappa_A(V_i)|$ ($B > A$) makes all single, double, sum, and difference frequencies nonstationary, leaving $O_N(\sqrt{\delta}) + O_{N,c,\delta}(\lambda_i/\ell_i) + O_N(\ell_i) + o(1)$.

\begin{remark}[Resonant cross-beam bias at fixed frequency ratios]
\label{rem:fixed-ratio}
The scale-separation step in Proposition~\ref{prop:ray-average} cannot be dropped for all-probe recovery. Take two opposite massless scalar beams with positive scaled amplitudes $s_1, s_2$, fixed unequal frequency ratios $c_1, c_2 > 0$, and fixed relative carrier phase offset $\Delta\varphi$ at the launch point. Because $c_1(1 - \omega_1\cdot n) - c_2(1 - \omega_2\cdot n)$ changes sign between the two beam directions, a unit launch direction $n$ achieves equal nonzero phase speeds $c_1(1 - \omega_1\cdot n) = c_2(1 - \omega_2\cdot n) = d_* > 0$. For $1/2 < \alpha < 1$, both phases along the initial segment of length $\ell = \lambda^\alpha$ agree up to $\Delta\varphi + O_N(\ell + \ell^2/\lambda)$, so their sine product averages to $\tfrac{1}{2}\cos\Delta\varphi$ and biases the ray-averaged null Ricci reading by $+2 d_*^2 s_1 s_2\cos\Delta\varphi$ (Supplemental Material, Appendix~A, Sec.~5). Equal phase speeds alone do not fix the sign of this bias, spacetime weak convergence still separates the beams, and fixed ratios succeed only on probe families bounded away from pairwise resonances---in contrast to the fixed transverse gates of Sec.~\ref{sec:nine-twentyone}.
\end{remark}

\section{Regularity threshold, relation to earlier work, and open directions}
\label{sec:scope}

The local $L^p$ condition ($p > 3$) in Theorem~\ref{thm:scale-free} excludes concentration of wave energy onto vanishingly thin null layers even when the limiting metric remains smooth.

\begin{proposition}[Energy concentration at the $L^2$ threshold]
\label{prop:concentration}
Consider the exact plane-wave metric $g_\varepsilon = -2\,du\,dv + a_\varepsilon^2(e^{2b_\varepsilon} dy^2 + e^{-2b_\varepsilon} dz^2)$ coupled to either $F_\varepsilon = a_\varepsilon e^{b_\varepsilon} f_\varepsilon\,du \wedge dy$ or $\phi_\varepsilon' = f_\varepsilon$, solving $-2a_\varepsilon''/a_\varepsilon - 2(b_\varepsilon')^2 = 2f_\varepsilon^2$. Choosing $\chi \in C_c^\infty(-1, 1)$ with $K_* = \int\chi^2 > 0$ and placing pulses at $u = j/n$ on a fixed positive interval with $(b_n', f_n) = \sum_j n\chi(n^3(u - j/n))(\cos(n^5 u), \sin(n^5 u))$ and $a_n(0) = 1$, $a_n'(0) = 0$ yields smooth exact solutions converging uniformly to the smooth limiting metric $a(u) = \cos(\sqrt{K_*}u)$, $b \equiv 0$, whose limiting energy is diffuse ($K_*\,du$) even though all microscopic wave energy concentrates on a set of measure $O(n^{-2})$ and the $p$-th power of the joint derivative norm scales as $n^{p - 2}$, violating Eq.~\eqref{eq:scale-free-reg} for every $p > 2$.
\end{proposition}

A single rescaled pulse $\varepsilon^{-1/2}\chi(u/\varepsilon)$ similarly produces a Lipschitz limiting metric $a = 1 - K_* u_+$ with distributional Ricci curvature $2K_*\delta_0\,du^2$ (Supplemental Material, Appendix~A, Sec.~7). Proposition~\ref{prop:concentration} diagnoses the failure of uniform integrability at $p = 2$ without locating a sharp transport threshold between $2$ and $3$; in contrast, Theorem~\ref{thm:crossing} controls bare $L^2$ edge energy on crossing rectangles through the special mixed-product structure of two characteristic families.

Taken together, these results place the problem alongside several strands of earlier work. Huneau and Luk~\cite[Sec.~8.10, Problems~8.11--8.14]{HuneauLuk2024} ask which effective matter systems survive high-frequency limits, while Green and Wald~\cite[Theorems~1--2]{GreenWald2010} isolate gravitational backreaction by subtracting the weak total matter stress; separating resolved-field stress exposes the reversible cross-sector exchange. Phase averaging motivated by independent astrophysical production---as in Cote and Fortin~\cite[Sec.~2.3, Eqs.~(2.18)--(2.23)]{CoteFortin2026}---or weak conversion from an initially photonic state---as in Chiba, Jinno, and Nomura~\cite[Secs.~III--V]{ChibaJinnoNomura2026}---restricts to smaller input cones, whereas here background and waves solve one coupled system with pulses prescribed as characteristic data. Exact dilaton--axion collisions by Garcia and Breton~\cite{GarciaBreton1996}, high-frequency plane collisions by Hogan and Walsh~\cite[Secs.~2, 4, and~5]{HoganWalsh2003}, and the unit-coupling EMDA family of Pope, Rohrer, and Whiting~\cite[Eqs.~(1.1)--(1.4)]{PopeRohrerWhiting2025} provide structural precedents, while resonant four-wave pair conversion over frequency-growing times studied by Kallberg, Brodin, and Marklund~\cite[pp.~2--4]{KallbergBrodinMarklund2004} uses a different scaling from our fixed intervals.

The chosen measurement therefore selects the justified reduction: geometry needs only the directional trace $dI$, individual sector energies require the observable real covariance governed by Theorem~\ref{thm:dichotomy}, and finite-aperture detectors require pulling back their full spatial and angular responses. Within the three regimes of Table~\ref{tab:regimes}, natural open questions remain: forward propagation for general couplings~\eqref{eq:general-action} at unrestricted frequency ratios, local realization of general angular data for Eq.~\eqref{eq:general-action} beyond two characteristic families, local realization of rougher incident measures beyond Eq.~\eqref{eq:incident-flux} or on long coupled slabs across caustics, and identifying any sharp integrability threshold between $L^2$ and $L^3$ for four-dimensional covariance transport.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25917473/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25917473}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations and to the numerical experiments. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\end{document}